\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Sharp factor bounds for covariance completion on trees},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\newcommand{\R}{\mathbb{R}}

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Covariance completion on trees]{Sharp factor bounds for covariance completion on trees}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\begin{document}
\begin{abstract}
For any $k$ real contrasts, their entire covariance matrix can be preserved together with the variances and tree edge covariances of the inputs using only $k+2$ latent factors. This is sharp already on a star. For a graph of treewidth $w\ge1$ we obtain a universal bound of $w+k+2$ and examples requiring $w+k+1$. The compression uses a quadratic matrix polynomial to discard the unobserved skew part of a cross Gram matrix.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & The optimal bound of $k+2$ factors on trees & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & A one-factor gap for general tree decompositions & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & A linear number of positive semidefinite blocks of order at most $2k+1$ & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & A sharp universal dimension of three for one contrast & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
How many factors are needed to preserve both local covariances and the covariance of $k$ sums? A star already needs $k+2$. The matching upper bound comes from factoring a one-variable polynomial. For the underlying completion problem see \cite{l}.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\node[pt,label=above:$u$] (u) at (0,1.6){};
\foreach \x/\name in {-1.3/A,0/B,1.3/C}{
 \draw[sea] (u)--(\x,.45);
 \node[tag] at (\x,.22){$\name$};}
\node at (0,-.55){three branches};
\draw[flow](2,.75)--(3.1,.75);
\node[tag] at(4.55,.75){$u,\ A+B,\ C$};
\draw[flow](6,.75)--(7,.75);
\draw[cool,->](7.4,0)--(9,0) node[midway,below]{$A$};
\draw[cool,->](9,0)--(8.2,1.38) node[midway,right]{$B$};
\draw[hot,->](8.2,1.38)--(7.4,0) node[midway,left]{$C$};
\node at(8.2,-.61){in $u^\perp$};
\end{tikzpicture}
\caption{Only the partial sum of the processed branches must be retained. Three unit leaves orthogonal to a nonzero centre can have zero sum by closing a triangle, which requires two transverse dimensions.}\label{fig:key}
\end{figure}
\endgroup
\section{Elimination by subtree sums}
Let $T$ be a tree on $n$ vertices. Assign a vector $u_i$ to vertex $i$, with prescribed squared norm $s_i$ and inner product $c_{ij}$ on each edge. These are the covariance data of centred random variables. Indeed standard independent factors with loadings $u_i$ realize any such Gram matrix. For fixed coefficients $a_{ij}$ we want the Gram matrix of $z_j=\sum_i a_{ij}u_i$, $1\le j\le k$.

Write $Z_v$ for the ordered tuple of $k$ sums restricted to the subtree rooted at $v$. All Gram matrices below retain the order of their columns.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
For $k\ge1$ the attainable contrast matrices are the projection of a system of $O(n)$ positive semidefinite constraints of order at most $2k+1$ and linear equalities. Every point of the projection has a realization in $\R^{2k+1}$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
At $v$ start with the Gram matrix of $u_v$ and the tuple $P=(a_{vj}u_v)_j$. Process children one at a time. For a child $w$, whose final matrix on $(u_w,Z_w)$ has already been computed, impose two blocks
\[
 \operatorname{Gram}(u_v,u_w,Z_w),\qquad
 \operatorname{Gram}(u_v,P,Z_w).
\]
In the first prescribe $s_v,c_{vw}$ and the child's final matrix. In the second prescribe the current matrix on $(u_v,P)$. Match the entire submatrix on $(u_v,Z_w)$ between blocks. Replace the current matrix by that on $(u_v,P+Z_w)$ obtained from the second by a fixed congruence. All entries of the replacement depend linearly on that block. After all children the current tuple is $Z_v$. Output the root sum submatrix. Every vector configuration passes these tests.

Conversely factor each block in dimension $2k+1$, possible since $k+2\le 2k+1$. Two lists with the same Gram matrix are related by an orthogonal map in that dimension. The rule matching their columns preserves norms of all linear combinations, hence gives an isometry of their spans even at rank loss, and one extends orthonormal bases.

Align the child's realized subtree with the first block on $(u_w,Z_w)$. Then align this whole extension with the second on $(u_v,Z_w)$. Align the previously processed part with the second on $(u_v,P)$. Both parts now share $u_v$, and the only new required edge has the prescribed inner product. The new tuple has precisely the required Gram matrix. This inductive gluing needs no division by a variance.
\end{proof}

\section{A rank obstruction}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
With one contrast, dimension three is necessary in general. With arbitrary $k$, any uniform dimension bound must be at least $k+1$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Use the star in Figure~\ref{fig:key} with unit diagonal and zero edge entries. In a plane the leaves would all lie on one line and three signed units cannot sum to zero. In three dimensions choose three unit vectors at angles of $120$ degrees in the orthogonal plane.

For the second assertion use $k$ unit leaves orthogonal to the unit centre and take the individual leaves as contrasts. The identity target forces all $k+1$ vectors to be orthonormal.
\end{proof}

Thus minimizing and maximizing any single contrast variance requires only blocks of order three, even for a vertex of unbounded degree. Convex combinations of feasible blocks fill the interval between endpoints and the gluing still uses three factors.

\section{Compressing a merge}

The large block of Theorem A records inner products which the next stage never reads. If $U$ and $V$ are two matrices of partial sums, only the symmetric part of $U^TV$ affects the Gram matrix of $U+V$. Keeping this part is equivalent to keeping one polynomial in one variable.

\begin{lemma}\label{lem:merge}
Let $U,V$ each have $k$ columns in a real Euclidean space. In $\R^{k+1}$ there exist $U',V'$ with
\[
 (U'+tV')^T(U'+tV')=(U+tV)^T(U+tV)\quad(t\in\R).
\]
\end{lemma}
\begin{proof}\phantomsection\label{pf:lem:merge}
The right side is a positive semidefinite real matrix polynomial. By Hanselka and Sinn \cite[Corollary 2.8]{hs} it is $Q^T Q$ with $k+1$ polynomial rows. In each column the diagonal polynomial is the sum of squares of its entries. Its degree is at most two, so each entry has degree at most one. Separate the coefficients of $Q$. No nonsingularity assumption is needed.
\end{proof}

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
For every $k\ge1$, the smallest universal factor dimension for $k$ contrasts with tree data is $k+2$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
In the current merge at $v$, retain $u_v$ and the two lists of projections of $P,Z_w$ onto its span. Apply Lemma~\ref{lem:merge} to their orthogonal parts in a space of dimension $k+1$. Restore the projections. The constant, quadratic and summed coefficients preserve respectively the Gram matrices of $P$, $Z_w$ and $P+Z_w$, all with their pairings with $u_v$. Thus we can align the previously processed part and the child just as in Theorem A. The other block on $(u_v,u_w,Z_w)$ has order $k+2$ already. At $u_v=0$ use zero projections. The induction preserves the final contrast matrix.

For sharpness take a unit centre perpendicular to unit leaves $x_0,\ldots,x_k$. Require the contrasts $x_i-x_0$, $1\le i\le k$, to have Gram matrix $I_k/k$. Their normalized versions $e_i=\sqrt k(x_i-x_0)$ are orthonormal. Equal leaf lengths force
\[
 \langle x_0,e_i\rangle=-1/(2\sqrt k),\qquad
 \left\|x_0+\sum_{i=1}^k e_i/(2\sqrt k)\right\|^2=3/4.
\]
A further leaf direction is indispensable. Conversely take that residual in a fresh direction and put $x_i=x_0+e_i/\sqrt k$. These leaves need $k+1$ dimensions and the centre needs another.
\end{proof}

\section{Graphs with small separators}
A tree decomposition consists of bags covering the vertices and edges. The bags containing each vertex form a connected subtree. Its width is the largest bag size minus one.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
For graphs admitting a decomposition of width $w\ge1$, dimension $w+k+2$ always suffices. Some graphs of width $w$ require $w+k+1$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Start with any realizing family. Root the decomposition and charge each vertex contribution to its highest bag. At each bag preserve its vectors and the $k$ accumulated sums, including all their mutual inner products. To attach a processed child first represent the parent bag and the child's sums with their original Gram matrix. These are at most $w+1+k$ vectors. Align the child on its sums and the shared bag vertices by isometry. Connectedness ensures that no other vertices are shared.

To combine the two partial lists at the parent, preserve their projections onto the parent bag span and use the lemma on the perpendicular parts of the original lists. Align the two pieces separately on their bag and list. This works in dimension $(w+1)+(k+1)$, irrespective of the number of children. An edge incident to a forgotten vertex cannot cross to a different branch outside the bag. Hence all required entries survive.

For the lower bound replace the centre of the star by a clique of $w$ orthonormal vectors, each adjacent and orthogonal to every leaf. Bags consisting of this clique and one leaf give width $w$. The leaves still require $k+1$ perpendicular dimensions.
\end{proof}
\Needspace{6\baselineskip}\section{Questions}
Does dimension $w+k+1$ suffice for all $w\ge2$? What is the optimal dimension if only the individual variances of $k$ contrasts have to survive, with their cross covariances free?

\end{document}